\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.04in,includefoot,footskip=20pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,booktabs,array,tabularx}
\usepackage[helvratio=1]{newtxtext}
\usepackage{newtxmath}
\usepackage[expansion=false,protrusion=false]{microtype}
\usepackage{graphicx,xcolor,tikz,enumitem,needspace}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing}
\usepackage{url}
\usepackage[hidelinks,bookmarksnumbered,hypertexnames=false]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{claim}{Claim}{Claims}
\crefname{remark}{Remark}{Remarks}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{appendix}{Appendix}{Appendices}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\setlist{topsep=.45em,itemsep=.22em,parsep=0pt}
\renewcommand{\arraystretch}{1.12}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\crefname{costlemma}{Lemma}{Lemmas}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\definecolor{deepblue}{HTML}{224769}
\definecolor{edgegray}{HTML}{535A62}
\definecolor{rust}{HTML}{923F23}
\newcommand{\E}{\mathbb E}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\fr}[1]{\{#1\}}

\makeatletter
\let\classnormalsize\normalsize
\renewcommand{\normalsize}{\classnormalsize\fontsize{11.1pt}{13.65pt}\selectfont}
\normalsize
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
 {1.55ex plus .35ex minus .2ex}{-.8em}{\normalfont\normalsize\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
 {-2.35ex plus -.5ex minus -.2ex}{1.05ex plus .2ex}{\normalfont\large\bfseries}}
\makeatother

\newcommand{\AuthorBlock}{%
\par\vspace{1.15em}
{\large
\href{https://orcid.org/0009-0005-5151-8621}{Jiale He}\textsuperscript{1}\qquad
\href{https://orcid.org/0009-0000-8327-9251}{Yihan Yu}\textsuperscript{2}\qquad
\href{https://orcid.org/0009-0003-7725-9694}{Xiaoxiao Fang}\textsuperscript{3}\par
\vspace{.35em}
\href{https://orcid.org/0009-0005-4938-8979}{Shuyue Zhao}\textsuperscript{3}\qquad
\href{mailto:jliu83@zjut.edu.cn}{Jian Liu}\textsuperscript{*}\qquad
\href{mailto:guodao@zjut.edu.cn}{Guodao Sun}\par}
\vspace{.9em}
{\small
\textsuperscript{1}College of Computer Science and Technology, Zhejiang University of Technology, Hangzhou, China\par
\textsuperscript{2}Cuiying Honors College, Lanzhou University, Lanzhou, China\par
\textsuperscript{3}Jianxing College, Zhejiang University of Technology, Hangzhou, China\par
\vspace{.5em}
\textsuperscript{*}Corresponding author: Jian Liu, \href{mailto:jliu83@zjut.edu.cn}{\texttt{jliu83@zjut.edu.cn}}\par}}
\newcommand{\AuthorMetadata}{Jiale He, Yihan Yu, Xiaoxiao Fang, Shuyue Zhao, Jian Liu, Guodao Sun}
\hypersetup{pdftitle={Sparse Couplings for Bit-Optimal Exact Sampling: Three versus Four Columns},pdfauthor={\AuthorMetadata},
pdfkeywords={exact sampling, sparse couplings, computational complexity, parity quantifiers, branching programs}}
\newcommand{\opt}{\sigma_*}

\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\parP}{\oplus\mathsf P}

\newcommand{\Feas}{\textsc{Feasible}}
\newcommand{\Size}{\textsc{Support}}

\newcommand{\one}{\mathbf 1}

\newcommand{\ceil}[1]{\lceil #1\rceil}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\thispagestyle{empty}
\vspace*{.12in}
\begin{center}
{\fontsize{20pt}{25pt}\selectfont\bfseries
Sparse Couplings for Bit-Optimal Exact Sampling:\\[3pt]
Three versus Four Columns\par}
\AuthorBlock
\end{center}

\vspace{.10in}
\begin{center}\large\bfseries Abstract\end{center}
\begin{list}{}{\setlength{\leftmargin}{.25in}\setlength{\rightmargin}{.25in}\setlength{\listparindent}{1.35em}\setlength{\parsep}{5pt}}
\item\relax
Drawing randomness in advance lets a channel simulator respond without
further coin tosses. For two possible requests, it prepares
a row and a column with prescribed marginal distributions and returns
the requested coordinate. The joint law of these answers is a coupling.
Each pair with positive probability specifies one response rule,
so the support size counts the distinct rules used.
Classical sampling theory gives the minimum expected number of fair
bits for a fixed joint law. Entropy bounds estimate the optimum over
all couplings of the prescribed marginals.
Prior work studied bit-optimal sampling and sparse couplings separately,
leaving open the complexity of satisfying both constraints at once.
Can the simulator attain the exact optimum using only prescribed pairs?
Can it do so with at most $K$ distinct pairs of its choice?

We classify the computational complexity of both problems by tracking
which pairs can label the leaves of a sampling tree that meets the
optimal stopping count at every depth. For any fixed window length $w$,
we construct a six-cycle instance in which every window of $w$ consecutive
depths admits a coupling that meets its targets, yet no single coupling
meets all targets. With a variable number of rows, both
problems are $\mathsf{BPP}^{\parP}$-complete for three columns and
$\PSPACE$-complete for four. With three columns, two periodicity bounds
let us evaluate exponentially many levels using ordinary and parity
quantifiers. Four columns allow arbitrary permutations of five states.
Even with exactly six extra pairs beyond one per row, both four-column
problems remain $\PSPACE$-complete. All classifications hold under
deterministic polynomial-time many-one reductions for both ratios of
binary integers and individually specified eventually periodic binary
expansions.
\end{list}
\clearpage

\section{Introduction}\label{sec:intro}

Suppose a simulator must toss all its coins before learning whether
to return a random row with law $p$ or a random column with law $q$.
It can sample a pair $(i,k)$ in advance and return the first coordinate
for a row request or the second for a column request, without tossing
another coin.
This is local channel simulation with two requests and randomness drawn
in advance~\cite[Sec.~9.3.1]{lichannel}. Each pair is a deterministic
response rule. How few rules suffice if the simulator must also
minimize the expected number of fair bits?

The simulator can choose any joint law $P$ with marginals $p,q$,
called a \emph{coupling}. For fixed $P$, Knuth and
Yao~\cite{ky} determine the minimum expected bit cost. When $P$ can
vary, the minimum coupling entropy estimates the optimum to within
two bits~\cite[Thm.~64]{lichannel}. Sparse transportation asks how few
pairs suffice if bit cost is ignored~\cite{kocaoglu,chen}. These results
leave open which pairs can be used at the \emph{exact} bit optimum.

\subsection{A prescribed list or a limit on its size}
Let $p=(p_i)_{i\in L}$ and $q=(q_k)_{k\in R}$ be positive rational
probability vectors on $n$ rows and $m$ columns. A binary tree reads
fresh independent fair bits for one draw. It must terminate almost
surely at a leaf labeled by a pair $(i,k)$ and induce a coupling $P$.
The \emph{support} of $P$ consists of the pairs with positive probability.
Its size $\|P\|_0$ counts each pair once across the entire tree.
Writing $T$ for the depth of the sampled leaf, define
\[
  C_*=\min\E T,\qquad
  \opt=\min_{\E T=C_*}\|P\|_0 .
\]
The first minimum allows every pair. The second counts the fewest pairs
needed to attain it. For $p=q=(3,3,2)/8$, two trees attain the minimum
mean of $9/4$ bits using three and five pairs, respectively.

\begin{description}[leftmargin=1.35em]
\item[\Feas.] Given a graph of permitted pairs
$E\subseteq L\times R$, can a tree attain $C_*$ using only edges of $E$?
An allowed edge may remain unused.
\item[\Size.] Given an integer $K$, can the simulator choose at most
$K$ distinct pairs and still attain $C_*$? Equivalently, is $\opt\le K$?
\end{description}

\paragraph{The cost of dropping one pair.}
Take $p=(3,13)/16$ and $q=(6,10)/16$. Every coupling has the form
\[
 P_t=\frac1{16}\begin{pmatrix}t&3-t\\6-t&7+t\end{pmatrix},
 \quad 0\le t\le 3.
 \qquad
 \begin{array}{c|rrrr}
 t&0&1&2&3\\ \hline
 \text{distinct pairs}&3&4&4&3\\
 16\,\min \E T\text{ for }P_t&42&30&30&34
 \end{array}
\]
The best three-pair coupling costs $34/16$ bits on average. Allowing
all four lowers the cost to $30/16$. Forbidding the upper-right pair
forces $t=3$, so \Feas{} fails even though that graph admits a coupling.
The only other way to use three pairs is $t=0$, so \Size{} fails for
$K=3$ as well.

Why list only integer values of $t$? All marginal masses are multiples
of $1/16$, so every bit-optimal tree stops by depth four
(\cref{lem:stop}). Hence $t$ is integral at the optimum.
For each fixed table, Knuth and Yao's rule counts a set bit of
weight $2^{-j}$ in an entry as $j2^{-j}$ in the mean. At $t=1$ the
four numerators $1,2,5,8$ give $4+6+12+8=30$ in the last row.

How hard are these decisions when the number of rows grows but the
number of columns stays fixed?

\Needspace{13\baselineskip}
\subsection{Complexity with three and four columns}
\paragraph{Input encodings.}
A \emph{ratio} input represents each probability by a quotient of two
binary integers. A \emph{separate display} gives each probability a binary
prefix and a nonempty repeating block, charging lengths individually.
We exclude infinite tails of ones, so terminating expansions repeat zero.
Each display converts to a ratio in polynomial time. In either encoding,
exact rational arithmetic of polynomial bit length detects malformed
inputs, including unnormalized laws.

\begin{theorem}[Three and four columns]\label{thm:boundary}
With a variable number of rows, each decision is complete for the
indicated class under deterministic polynomial-time many-one reductions.
Both input encodings give the same table.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Columns & \Feas & \Size\\
\midrule
Three & $\mathsf{BPP}^{\parP}$ & $\mathsf{BPP}^{\parP}$\\
Four  & $\PSPACE$             & $\PSPACE$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
Here $\mathsf{BPP}^{\parP}$ is bounded-error randomized polynomial time
with a parity oracle. In the reductions for \cref{thm:boundary}, each
row can have just one set bit per repeating block, with a common
polynomial-length block for the column digits. For three columns,
\Feas{} remains hard even with $C_*=3$ and an ordinary coupling
positive on every allowed edge (\cref{prop:paritylower}).

Every row needs at least one pair. Does four-column hardness persist
with just a few extra pairs? The \emph{excess} is $|E|-n$ for
\Feas{} (allowed pairs) and $K-n$ for \Size{}
(budgeted pairs).
\begin{theorem}[Six extra pairs]\label{thm:sixfields}
With four columns and excess exactly six, both decisions are
$\PSPACE$-complete in both encodings under deterministic polynomial-time
many-one reductions. For \Feas{}, hardness holds with six rows of
degree two, all other rows of degree one, uniform columns and $C_*=9/2$.
\end{theorem}

\paragraph{Why the encoding matters.}
Even short individual periods can have a least common multiple
superpolynomial in the input length. A \emph{common display} lists
all prefixes at a common length and all periods at a common length,
both in full.
For a fixed number of columns, this puts \Feas{} in polynomial time and
\Size{} in $\NP$ (\cref{prop:graph}).

\subsection{Prior work and the exact bit constraint}

\paragraph{Which law should the simulator sample?}
Exact samplers take a law as input~\cite{saad,draper}. Across draws,
one can recycle bits~\cite{recycle} or study persistent space near the
entropy limit~\cite{spaceentropy}. We choose the joint law for one draw.
Channel simulation also motivates minimizing the entropy of a common
seed~\cite{cgv,li,compton}. In our example, strict concavity puts the
entropy minimum at an endpoint of $P_t$, while both bit optima lie inside.

\paragraph{How many rules are needed?}
Kocaoglu et al.~\cite[Thm.~2 and Sec.~5.8 of the extended version]{kocaoglu}
prove that minimizing seed support in a two-request functional
representation is NP-hard. Merging seed values with identical answers
gives a coupling, and any coupling supplies a seed.
Minimizing the number of pairs is the uniform pure fixed-charge
transportation problem~\cite{chen}. For some $\eta>0$, even a $(1+\eta)$-approximation
is NP-hard with one uniform marginal of growing size~\cite[Cor.~6.2]{wang}.
In our three-column reduction, both yes and no instances admit couplings
positive on every allowed edge. The bit constraint distinguishes them.

\paragraph{How do choices interact over time?}
Multistage matching~\cite{chimani} and maintenance~\cite{gupta} can charge
for changing solutions or reacquiring an item. A sampling tree counts
each pair once across all depths, though each use affects later choices.

\subsection{How the number of columns controls the computation}\label{sec:route}
Bit optimality fixes how many paths must have stopped at each depth.
The leaf labels encode a computation. One coupling must meet all
targets. For any fixed window length, \cref{sec:model} gives a six-cycle
instance solvable on every window but infeasible globally.

At a \emph{cut} of depth $j$, count the length-$j$ strings on which
the sampler has stopped. Each has mass $2^{-j}$, so row $i$ can account
for at most $\floor{2^jp_i}$ strings, and similarly for each column.
The side with smaller total capacity sets the target and \emph{binds},
using all its units. Both sides bind in a tie. Each unused unit of mass
$2^{-j}$ is a \emph{slot}. Slots double at the next cut before new digits
arrive. Each new leaf consumes a row and a column unit along an allowed edge.

\paragraph{Three columns restrict the period.}
Work backward through an interval where the rows bind. The distributions
of column slots permitting a continuation form an integer box intersected
with a fixed-sum plane. Each nonempty proper set of columns is a
singleton or the complement of one, so the matching inequalities give
six endpoints. Inverting the doubling step halves the rounding error,
and restoring the sum adds at most one. Relative to a reference box
from the fractional remainders, each endpoint needs one correction bit.

The six bits lie on a ring. Tightening one lower bound uses the two
neighboring upper bounds, and conversely. Repeating any block of updates
eventually gives a cycle of length one or two. Just before the row slack
vanishes, a single row slot remains. Its row is adjacent to a pair of
columns or to all three. A three-cycle on the pairs would require three
paths to stay disjoint at every intermediate cut. Ruling this out gives
the same period bound for relations between intervals.

\paragraph{From periods to parity.}
As in bit reductions and leaf languages~\cite{hertrampf,selivanov}, we
read an implicit word of exponential length. Modular powering retrieves
any digit from its binary address. The two period bounds and a local
divisor argument~\cite{localdiv} let us evaluate products by ordinary
and parity quantifiers. For the matching lower bound, swaps, one-way
choices and resets on two states implement a universal quantifier
followed by an existential quantifier and a parity test. A
Chinese remainder construction orders the instructions using short periods,
as in unary automata~\cite{stockmeyer,fernau}. One slot carries the state.

\paragraph{Four columns permit arbitrary permutations of five states.}
Two slots in distinct columns occupy one of six unordered pairs.
Use five positions for data and call the empty one the \emph{hole}.
Slide a neighboring state into the hole. Two closed walks of the hole
give a transposition and a five-cycle. The next enabled move excludes
any state left behind in the new hole.

The power of a succinct word can depend on the group it acts
on~\cite{bartholdi}. Here the full permutation group on five states
lets an exponentially long program simulate a quantified Boolean
formula~\cite{barrington,cai}. A polynomial-length program decodes
each instruction from residues of the frame index. Splitting rows into
short periodic components can increase the excess. To keep it at six
in both encodings, a separate three-slot construction uses identical
row digits for two permutations. Local column digits select between
them, and single-neighbor rows enforce these digits within four
uniform columns.

\paragraph{Proof structure.}
\Cref{sec:model,sec:machines} develop the matching rule and the finite
computations. \Cref{sec:three,sec:exactlower} give the three-column bounds.
\Cref{sec:four} proves the four-column results. Appendices~\ref{sec:logicproofs}
and~\ref{sec:clockproof} supply the auxiliary proofs. Appendix~\ref{sec:repro}
documents the computational checks.

\Needspace{12\baselineskip}
\section{Background and the optimal stopping rule}\label{sec:model}

\begin{table}[!h]
\centering
\caption{Key notions for sparse couplings and the four-column construction.}
\label{tab:concepts}
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}X@{}}
\toprule
Notion & Meaning\\
\midrule
\Feas & Can a bit-optimal tree use only pairs in $E$? Some may remain unused.\\
\Size & Can a bit-optimal tree use at most $K$ distinct pairs, chosen freely?\\
Excess & Pairs beyond one per row, $|E|-n$ for \Feas{} and $K-n$ for \Size{}.\\
\midrule
Slot & One unused unit of row or column capacity, of mass $2^{-j}$ at depth $j$.\\
Binding side & A side that uses all its capacity at the stopping target. Both sides can bind.\\
Schedule & A sequence of tables, one per depth, counting new leaves for each pair.\\
\midrule
Cell & A state with two slots in distinct columns, e.g., $03$ for columns $0$ and $3$.\\
Double & A state with both slots in one column, e.g., $33$ for two slots in column $3$.\\
Hole & The one cell left empty by the five intended states in the six-cell encoding.\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Sampling and couplings}

\paragraph{Sampling a fixed distribution.}
Knuth and Yao~\cite{ky} minimize the expected number of fair bits
needed to sample a fixed law $r$. Let $d_j(x)$ be the $j$th binary
digit of $x$, with $d_0(x)=\floor{x}$ and terminating expansions for
dyadic rationals. Place one leaf labeled $i$ at each depth $j$ with
$d_j(r_i)=1$ (see also~\cite[Thm.~1]{draper}). Each such leaf has
probability $2^{-j}$, and the Kraft sum is one. By depth $j$ the leaves
labeled $i$ account for $\floor{2^j r_i}$ strings of length $j$, the
most that $r_i$ permits. For a fixed coupling $P$, the labels are
pairs, so the minimum expected cost is $\sum_{i,k}g(P_{ik})$, where
\[
   g(x)=\sum_{j\ge1} j2^{-j}d_j(x).
\]
This entry cost is nonconcave since $g(1/2)=1/2$ while
$g(3/8)=g(5/8)=7/8$. Thus the concave-cost framework
of~\cite{wang} does not directly optimize bit cost.

\paragraph{Sampling with prescribed marginals.}
Among joint laws with row sums $p$ and column sums $q$, let $H_*$
be the minimum Shannon entropy in bits. Li's bound~\cite[Thm.~64]{lichannel}
gives $H_*\le C_*\le H_*+2$. Which pairs can the simulator use
while attaining $C_*$ exactly?

\paragraph{Optimal stopping at every depth.}
To test whether the permitted pairs can realize all optimal stopping
counts together, consider the \emph{cut} at depth $j$. It contains
all length-$j$ strings, including extensions of earlier leaves.
Row $i$ can account for at most $\floor{2^jp_i}$ strings and column
$k$ for at most $\floor{2^jq_k}$. These are the capacities in
\cref{tab:concepts}.

For a number $x$ put $f_j(x)=\fr{2^jx}$.
For $j\ge1$ we have $d_j(x)=\floor{2^jx}-2\floor{2^{j-1}x}$.
Write $a_j,b_j$ for the vectors of new row and column digits. Define
\[
 U_j=\sum_i f_j(p_i),\qquad V_j=\sum_k f_j(q_k),\qquad
 s_j=U_j-V_j,\qquad S_j=2^j-\max(U_j,V_j).
\]
Both fractional sums are integers since each marginal sums to one. At cut $j$ the
rows bind if $s_j\ge0$ and the columns bind if $s_j\le0$, with a tie at zero.

\begin{lemma}[Simultaneous stopping]\label[lemma]{lem:stop}
The greatest possible stopped count at depth $j$ is
$S_j=\min(\sum_i\floor{2^jp_i},\sum_k\floor{2^jq_k})$.
A sampler has minimum mean precisely when it attains these counts at
every depth, and
\[
                          C_*=\sum_{j\ge0}(1-2^{-j}S_j).
\]
\end{lemma}
\begin{proof}
A leaf at depth $d\le j$ accounts for $2^{j-d}$ strings at cut $j$.
Each uses one unit of both its row and column capacity.
Start with $S_0$ leaves. Double the preceding endpoint counts at each
step. They fit the new floors, so each side can supply $S_j-2S_{j-1}$
further units. Pair these arbitrarily on unused prefixes, which suffice
since $S_j\le 2^j$. The mass still alive is at most $2^{-j}\max(n,m)$.
It tends to zero, giving both marginal laws and almost-sure termination.
Summing the tails proves the formula. Any shortfall increases the mean.
\end{proof}

\subsection{Why a bounded window of cuts cannot suffice}
For a fixed table $P$, expanding each entry in binary~\cite{ky} attains
the maximum $N_j(P)=\sum_{i,k}\floor{2^jP_{ik}}$ simultaneously at all
depths. Thus \Feas{} requires one $P$ on $E$ with $N_j(P)=S_j$ for all $j$.

Choosing a different table for each window can miss a global obstruction.
For any $h\ge3$ put $r=2^{h-2}$. On the six-cycle with row neighborhoods
$12,23,31$, take $p=(1,2r-2,2r+1)/(4r)$ and $q=(2,r-1,3r-1)/(4r)$.
All possible couplings and the endpoint counts are
\[
 P_t=\frac1{4r}\begin{pmatrix}
 t&1-t&0\\0&r-2+t&r-t\\2-t&0&2r-1+t
 \end{pmatrix},\quad 0\le t\le1 .
 \quad
 \begin{array}{c|ccc}
 j&S_j&N_j(P_0)&N_j(P_1)\\\hline
 1&1&0&1\\
 2\le j\le h-2&2^j-2&2^j-2&2^j-2\\
 h-1&2^{h-1}-1&2^{h-1}-1&2^{h-1}-2
 \end{array}
\]
In the middle row $2^{h-j}$ divides $r$ and is at least four.
Both endpoint trees stop by depth $h$. Each window of $h-2$ consecutive
depths omits $1$ or $h-1$, so one endpoint meets all its targets.
Yet only $t=1$ permits a stop at depth one, in the bottom-right entry.
It misses one unit at $h-1$. Every other table loses at least $1/2$
at depth one, so the unique best table on this graph costs $C_*+2^{1-h}$.

\subsection{The matching rule on a prescribed graph}

\begin{definition}[Slack and schedules]\label[definition]{def:slack}
Let $u_j,v_j$ be the row and column floors minus the stopped endpoint
counts. A schedule is a sequence of nonnegative integer tables $M_j$
giving the multiplicities of \emph{new} leaves at depth $j$. Its support
is the union of the supports of all $M_j$.
\end{definition}
At the next cut, each slot doubles under the same label. Each new leaf
matches a row and a column unit along an edge of $E$.
\Cref{tab:notation} summarizes the notation.

\begin{table}[ht]
\centering
\caption{Notation at depth $j$. Each unit of capacity has mass $2^{-j}$.}
\label{tab:notation}
\begin{tabularx}{\linewidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
\toprule
Symbol & Term & Meaning\\
\midrule
$a_j,b_j$ & New digits & A label is active if its new digit is one.\\
$U_j,V_j$ & Remainder sums & Sums of fractional parts after scaling by $2^j$.\\
$s_j$ & Imbalance & $U_j-V_j$. Rows bind for $s_j\ge0$, columns for $s_j\le0$.\\
$S_j$ & Stopping target & Maximum number of length-$j$ strings already stopped.\\
$u_j,v_j$ & Slack vectors & Slots left on each row and column after matching.\\
$M_j(i,k)$ & New matches & Number of depth-$j$ leaves labeled $(i,k)$.\\
$P_{ik}$ & Coupling entry & Total probability $\sum_{j\ge0}2^{-j}M_j(i,k)$ of one pair.\\
\bottomrule
\end{tabularx}
\end{table}
For an optimum we must have
\begin{equation}\label{eq:slack}
      \one^\top u_j=(-s_j)_+,\qquad \one^\top v_j=(s_j)_+ .
\end{equation}
In particular at least one vector vanishes. A transition from
$(u,v)$ to $(u',v')$ at the next digit $(a,b)$ is possible precisely
when the two vectors
\begin{equation}\label{eq:transition}
                  2u+a-u',\qquad 2v+b-v'
\end{equation}
are the margins of a nonnegative integer table supported on $E$.
At depth zero use the integer parts and zero preceding slack. Reject
negative components. Otherwise copy labels according to their
multiplicities and test for a bipartite perfect matching. The common
total in \eqref{eq:transition} counts the new leaves, so
\cref{lem:stop} realizes every infinite schedule with these transitions.

\paragraph{A slot in the two-by-two example.}
Take $p=(3,13)/16$ and $q=(6,10)/16$ as in \cref{sec:intro}.
Depths one and two force one new leaf each, at $(2,2)$ and $(2,1)$
respectively. At depth three, $a_3=(1,0)$ and $b_3=(1,1)$. Matching
the first row to either column leaves one slot in the other. At depth
four this slot doubles and both new row units must match that column.
The choices give $P_2$ and $P_1$, respectively.

\subsection{Finite horizon and support budgets}
Tracking unused units avoids a pitfall. Restricting tables to the
input denominator can miss optima. On the six-cycle
with neighborhoods $12,23,31$, take $p=(1,1,3)/5$ and $q=(2,1,2)/5$.
In edge order $11,12,22,23,31,33$, the only tables in fifths have
numerators $(0,1,0,1,2,1)$ and $(1,0,1,0,1,2)$.
Both give $N_2=1<S_2=2$. Yet $(1,2,1,2,5,4)/15$ attains the targets
$0,0,2,6$ at depths zero through three. The deficits $2^j-N_j$ and
$2^j-S_j$ repeat every four steps since $2^4\equiv1\bmod 15$.

\begin{proposition}[Finite graph test]\label[proposition]{prop:graph}
For a common denominator $D$, \Feas{} reduces to finding a reachable
directed cycle in a graph of at most $D\binom{n+m-2}{n-1}$ states.
For a common display of total prefix and block length $T$,
replace $D$ by $T$. Both decisions
are in $\PSPACE$. For fixed $\min(n,m)$ and common displays, \Feas{}
is polynomial-time decidable and \Size{} belongs to $\NP$.
\end{proposition}
\begin{proof}
A state stores the two slack vectors and a phase, either $2^j\bmod D$
or the cut position in the common display with the ends of its
repeating block identified. The phase fixes the fractional parts,
next digits and slack totals. Positive row slack is at most $m-1$,
so its weak compositions number at most $\binom{n+m-2}{n-1}$.
The column bound is symmetric.

A walk as long as the state bound repeats a state. Keep the prefix
to its first visit and loop the segment between visits. Guess the
walk using one state, a counter and the matching test. For \Size{}
first guess at most $K$ edges.
A product of input denominators has polynomial bit length, also
after converting separate displays. Savitch's theorem~\cite{savitch}
gives the space bound. With a common display and fixed smaller side,
the graph has polynomial size.
\end{proof}
\begin{lemma}[Forcing a prescribed graph]\label[lemma]{lem:force}
If every marginal probability is below one, a \Feas{} instance with
$e$ allowed edges reduces to a \Size{} instance with threshold $e$.
The reduction retains the dimensions, the eventual period lengths and
any upper bound on total slack.
\end{lemma}
\begin{proof}
Prepend $e$ binary positions, each naming a different edge by
a single row digit and a single column digit. The old probabilities
are scaled by $2^{-e}$. There is no carry, and both totals are
$1-2^{-e}+2^{-e}=1$. Each position has zero slack and forces its
edge. One live prefix remains. Since $S'_{e+j}=2^j(2^e-1)+S_j$,
its continuation must meet all the original targets. The $e$ forced
pairs exhaust the budget, so only those pairs may occur. Conversely
any feasible old tree completes the prefix. The unrestricted mean changes from $c$ to
$2+(c-2)2^{-e}$. Denominator bit lengths grow by at most $e$.
\end{proof}

\section{Two finite computations inside the sampler}\label{sec:machines}
Both lower bounds encode exponentially long computations in sampling
choices. Three columns test two states, and four columns permute five.
We describe these operations before specifying the probabilities.
Each circuit lists its input wires explicitly. We read products from
left to right, so $(a,c)\in RS$ means that some $b$ satisfies
$(a,b)\in R$ and $(b,c)\in S$.

\subsection{A two-state test for three quantifier blocks}\label{sec:pairtest}

Write $\bigoplus_z C(x,y,z)$ for the parity of the number of strings
$z$ satisfying $C$. We use two facts from \cref{sec:logicproofs}.
In a fixed finite monoid where every element has eventual period
dividing two, ordinary and parity quantifiers express products.
The language $\forall x\,\exists y\,\bigoplus_z C(x,y,z)$ is complete
for $\mathsf{BPP}^{\parP}$.

A parity test can exchange two states. To place an existential choice
outside it, we let odd and even parity enable opposite directions
of a transition. A final test after each block implements universal
quantification. Block order matters even though the input gives only
separate periods.

\Needspace{8\baselineskip}
\begin{proposition}[Products of two-state relations]\label{prop:twostate}
An input circuit on $h$ address bits specifies, in lexicographic
order, $2^h$ binary relations on $\{A,B\}$. Deciding whether their
product contains $(A,A)$ is $\mathsf{BPP}^{\parP}$-complete under
deterministic polynomial-time many-one reductions. Hardness holds
for the fixed alphabet
\[
 I,\qquad X=\{(A,B),(B,A)\},\qquad
 J=I\cup\{(B,A)\},\qquad E=\{(B,A)\},
\]
where $I$ is the identity.
\end{proposition}
\begin{proof}
Every two-state relation satisfies $R^2=R^4$. A relation with
both cross edges is the exchange or has full square. With at most
one cross edge its square retains its loops and retains the cross
edge precisely when present and incident with a loop. Its square
is therefore idempotent in both cases.
The circuit gives the letter at an address in polynomial time.
Thus \cref{lem:parityproduct,thm:normalparity} give membership.

For hardness, take $C$ from \cref{thm:normalparity} and addresses
$(x,y,t,z)$ with a two-bit tag $t$. At tags zero
and two output $X$ if $C(x,y,z)=1$. At tag one output $J$ for
$z=0^{|z|}$. At tag three output $E$ for $y=1^{|y|}$ and
$z=0^{|z|}$. Output $I$ elsewhere. This is a polynomial-size
address circuit. Writing $\pi=\bigoplus_z C(x,y,z)$, each block
before its optional closing letter contributes $X^\pi J X^\pi$.
This relation has both loops and one cross edge, directed from $A$
to $B$ exactly when $\pi=1$. Thus one can move from $A$ to $B$ by the
end of the $y$ scan precisely when some block has odd parity. The closing letter
requires $B$ and returns to $A$ for the next $x$. The product contains
$(A,A)$ precisely when the quantified sentence holds.
\end{proof}

\subsection{Two slots on four columns}\label{sec:cells}
Throughout the tail, the rows bind. Each active row supplies one new
leaf, leaving two column slots in total. By \eqref{eq:transition} the
next step doubles the slots, adds the new column digit and matches
each active row.

\paragraph{Reading the states.}
Let $C=\{0,1,2,3\}$ index the columns. A run is in a \emph{cell} $ij$
if the two slots lie in distinct columns $i<j$, and in a \emph{double}
$ii$ if both lie in column $i$. For example, $03$ places one slot in
each of columns $0$ and $3$, while $33$ places both in column $3$.
Each run uses one pair of slots. To describe a permutation, track
five runs together. Their intended positions occupy five of the six
cells. The remaining cell is the \emph{hole}.

\paragraph{Moving the hole.}
Moving the hole from $23$ to $03$ slides the state at $03$ into $23$.
Give column $2$ a new digit of one and activate rows $01,02,23$,
named by their neighboring columns. From the doubled input and new
digit remove one unit per active row, as shown in \cref{tab:move}.

\begin{table}[ht]
\centering
\caption{All possible outputs for the move from $03$ into hole $23$,
including detours and doubles. A dash means no assignment is possible.}
\label{tab:move}
\begin{tabular}{@{}cl@{\qquad\qquad}cl@{}}
\toprule
Input & Possible outputs & Input & Possible outputs\\
\midrule
$01$ & $01,11$ & $23$ & ---\\
$02$ & $02,22$ & $00$ & $00$\\
$03$ & $03,23,33$ & $11$ & ---\\
$12$ & $12$ & $22$ & ---\\
$13$ & $13$ & $33$ & ---\\
\bottomrule
\end{tabular}
\end{table}

For instance, from $03$ the available units are $0,0,2,3,3$.
The first row takes $0$. If the second takes $0$, the third can take
$2$ or $3$. If the second takes $2$, the third must take $3$.
Permuting columns gives every move between cells sharing a coordinate.
For a disabled move with digit $z$, use the three pairs containing
$z$. Each other column can supply at most one unit. If neither old
coordinate is $z$, both must supply a unit, since only one can come
from $z$. If one is $z$, the other can supply zero or one.
In either case the unique cell output is the original cell, always
attainable. No enabled or disabled move can turn a double into a cell.

Choosing $03$ in the third row of \cref{tab:move} leaves the moving
state in the new hole. Disabled steps preserve it or produce a double.
The next enabled step excludes its own hole. Requiring a final cell
other than the last hole therefore rules out all such detours, even
on the last move.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,line width=1.05pt]
\tikzset{cellpos/.style={draw=deepblue,minimum width=8mm,minimum height=6.5mm,
 rounded corners=1.2pt},hole/.style={cellpos,densely dashed,draw=rust}}
\begin{scope}[xshift=-3cm]
\node[hole] (a) at (0,1) {$23$};
\node[cellpos] (b) at (-1.25,-.7) {$02$};
\node[cellpos] (c) at (1.25,-.7) {$03$};
\draw[->] (a)--(b);\draw[->] (b)--(c);\draw[->] (c)--(a);
\node at (0,-1.5) {$T$};
\end{scope}
\begin{scope}[xshift=2.65cm]
\node[hole] (d) at (-1.6,.83) {$23$};
\node[cellpos] (e) at (0,.83) {$02$};
\node[cellpos] (f) at (1.6,.83) {$01$};
\node[cellpos] (g) at (1.6,-.7) {$12$};
\node[cellpos] (h) at (0,-.7) {$13$};
\node[cellpos] (i) at (-1.6,-.7) {$03$};
\draw[->] (d)--(e);\draw[->] (e)--(f);\draw[->] (f)--(g);
\draw[->] (g)--(h);\draw[->] (h)--(i);\draw[->] (i)--(d);
\node at (0,-1.5) {$R$};
\end{scope}
\end{tikzpicture}
\caption{The dashed cell is the initial hole. Arrows follow the hole,
so the first arrow of $T$ takes the hole from $23$ to $02$ and the
state at $02$ moves to $23$. Both walks restore the hole to $23$.}
\label{fig:walks}
\end{figure}

\paragraph{Two generators.} The two closed walks in \cref{fig:walks} have the following actions:
\[
 \begin{array}{c|l|l}
       &\text{successive holes}&\text{effect on the data}\\ \hline
  T&23,02,03,23&\text{exchange }02,03\\
  R&23,02,01,12,13,03,23&\text{cyclic decrement on }02,01,12,13,03 .
 \end{array}
\]
These are sliding moves in the sense of Wilson~\cite{wilson}.
Conjugating the exchange by the cycle gives the edge transpositions
of a connected graph, which generate $S_5$. Since this group is fixed,
each permutation is a positive word of bounded length in $T,R$.
Disabling every move gives the identity and leaves the hole at
$23$ for the next walk. Conditional instructions follow by concatenating
the two alternative words, enabling just the one selected by the bit.
Column digits are independent of the bit. Every row digit is a constant,
a bit or its complement.

\section{A parity upper bound for three columns}\label{sec:three}
When rows bind, two products track six endpoints (two per column)
through exponentially many layers. The inner product propagates bounds
backward through intervals of column slack. The outer product runs
forward on the four row types at interval boundaries. Both satisfy
$h^a=h^{a+2}$ for a fixed $a$.

Write $B_s(L,H)=\{x\in\mathbb Z^3:\one^\top x=s,\ L\le x\le H\}$,
with coordinatewise inequalities. A nonempty slice is \emph{tight}
if each coordinate attains both bounds.

\subsection{The exact inverse of a layer}
Suppose rows bind on both sides of a layer, with nonnegative column
slack totals $s,t$ before and after it. Each of $A$ active rows supplies
one new leaf. Reject any without a neighbor. Among active rows, let $\ell_i$
count those confined to column $i$ and $r_i$ those allowed to use $i$.
For column digits $b$ we necessarily have $A+t=2s+\one^\top b$.
\begin{lemma}[Six endpoints]\label[lemma]{lem:box}
If the acceptable successor slacks form a tight slice $B_t(L,H)$,
the predecessor set is $B_s(D,F)$ for
\begin{equation}\label{eq:box}
 d_i=\frac{L_i+\ell_i-b_i}{2},\qquad e_i=\frac{H_i+r_i-b_i}{2},
 \qquad D_i=\ceil{d_i},\qquad F_i=\floor{e_i}.
\end{equation}
It is empty precisely if $D_i>F_i$ for some $i$, $\sum D_i>s$ or
$\sum F_i<s$. Otherwise its tight bounds, for $\{i,j,k\}=\{1,2,3\}$,
are
\begin{equation}\label{eq:tight}
      \max(D_i,s-F_j-F_k),\qquad \min(F_i,s-D_j-D_k).
\end{equation}
These lie within one of $d_i,e_i$, respectively.
\end{lemma}
\begin{proof}
The new column counts fill $B_A(\ell,r)$. For a matching of column copies
to active rows, Hall's conditions for singletons give the upper bounds,
and those for pairs give the lower bounds on the missing column.
Assigning rows to a given column whenever possible or avoiding it
whenever possible attains both extremes.

The two slices sum to $B_{A+t}(\ell+L,r+H)$. For any $z$ there,
seek $x$ of sum $A$ with
\[
             x_i\in[\ell_i,r_i]\cap[z_i-H_i,z_i-L_i].
\]
These intervals are nonempty. Their lower endpoints sum to at most $A$
precisely when $z(I)\le H(I)+A-\ell(I^c)$ for each subset $I$,
where parentheses denote coordinate sums. For singletons use
$z(I)\le H(I)+r(I)$ and tightness of $r(I)$. For pairs subtract the
lower bound on $z(I^c)$ from $A+t$ and use tightness of $L(I^c)$.
The empty and full cases follow by summing the bounds. Exchanging the
two summands gives the corresponding test for the upper endpoints,
so the intervals contain an integer selection of sum $A$.

Now $z=2v+b$ for the preceding slack $v$, proving \eqref{eq:box}.
Since $b_i\le1$ we have $D\ge0$. Filling the other intervals yields the emptiness
test and \eqref{eq:tight}. Tightness before rounding gives
$s-e_j-e_k\le d_i$ and $s-d_j-d_k\ge e_i$. Rounding the two
half-integers changes their sum by at most one.
\end{proof}

\paragraph{The reference slice.} Suppose the rows bind. At cut
$j$ let each row distribute its remaining mass $f_j(p_i)$ freely among
its neighbors $N_i$, in units of $2^{-j}$. Subtract the column remainders
$f_j(q_k)$ from the column sums. By the real version of the matching
argument the resulting vectors fill the tight real slice of sum $s_j$
with endpoints
\begin{equation}\label{eq:real}
 l_{jk}=\sum_{i:N_i=\{k\}} f_j(p_i)-f_j(q_k),\qquad
 h_{jk}=\sum_{i:k\in N_i} f_j(p_i)-f_j(q_k).
\end{equation}
All integer points are nonnegative since $l_{jk}>-1$.
Every infinite continuation has its slack in this slice, by collecting
all future leaves. The real endpoints obey \eqref{eq:box} before
rounding, by the digit identity $2f_j(x)=a_{j+1}(x)+f_{j+1}(x)$.

If the slice contains an integer point, rounding and tightening
move each endpoint inward by strictly less than two. Direct rounding
costs less than one and each complementary bound in \eqref{eq:tight}
combines two such errors. Taking the tighter bound preserves the
strict inequality, as does each backward step, which halves the
discrepancy and adds at most one by \cref{lem:box}.
\subsection{Switches of the binding side}
Reject isolated rows. Group the rest by the seven nonempty neighborhoods,
storing only total slack $u_g$ and the count $a_g$ of individual
set digits per group at each depth. Taking digits of the summed masses
would introduce carries. When $s_j<0$, columns have zero slack and
rows have at most two unused units, giving at most $\binom82=28$
vectors of the required sum. For $s_j\ge0$ use $u=0$.

For consecutive row vectors $u,u'$ take
\begin{equation}\label{eq:group}
                         c_g=2u_g+a_g-u'_g
\end{equation}
copies of neighborhood $g$, rejecting negative counts. This transition
is exact. From any actual row slacks realizing $u$, the $2u_g+a_g$
available units have identical neighborhoods. Reserve any $u'_g$
and assign the rest to the chosen columns. Repeat at the next step.
Nonnegative individual deficits with vanishing total mass give the
required limiting marginals.

\subsection{A six-bit certificate}\label{sec:ring}
A mask is a subset of the sites $0,\ldots,5$ of a cycle. At site $u$
with neighbors $v,w$, update only $u$ by one of the rules
\begin{equation}\label{eq:gates}
 u\gets0,\qquad u\gets1,\qquad
 u\gets u\lor(v\lor w),\qquad u\gets u\lor(v\land w).
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line width=1.05pt]
\foreach \i/\name in {0/x_1,1/y_2,2/x_3,3/y_1,4/x_2,5/y_3}
  \node[circle,draw=deepblue,minimum size=7.3mm,inner sep=1pt]
          (x\i) at ({90-60*\i}:1.22) {$\name$};
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/0}
    \draw[edgegray] (x\i)--(x\j);
\draw[-{Latex},rust] (x5)--(x0);
\draw[-{Latex},rust] (x1)--(x0);
\node[anchor=west,align=left] at (2.0,0) {Lower endpoint at column $1$\\[4pt]
$\max\{D_1,s-F_2-F_3\}$\\[9pt]
Its two neighboring sites encode changes\\
of the upper endpoints at columns $2,3$.};
\end{tikzpicture}
\caption{Endpoint dependence for a three-coordinate slice of fixed sum.
A site is adjacent to the two endpoints that can tighten its bound.
Its cyclic order is the key to the period bound.}
\label{fig:ring}
\end{figure}

\begin{lemma}[Six-site lemma]\label[lemma]{lem:ring}
A composition of the gates in \eqref{eq:gates} has no orbit of least
period greater than two. This remains true if at selected steps some
masks are sent instead to an absorbing failure state.
\end{lemma}
\begin{proof}[Proof idea]
Stack three successive masks as rows. On a hypothetical longer cycle
they stay incomparable. Whenever an active site becomes nonconstant
again, it recovers its previous nonconstant three-entry pattern. A shift of the rows by
one lap contradicts this. See \cref{sec:logicproofs} for the proof.
\end{proof}

\subsection{Reading products with parity}\label{sec:logic}

Let $\mathcal F$ consist of fixed formulas with total polynomial-time
predicates, Boolean operations and string quantifiers $\exists,\forall,\bigoplus$
(the last tests odd cardinality). Bit lengths are polynomially bounded
and polynomial-time computable from the input and earlier variables.
Reject malformed inputs.

\begin{lemma}[Periods dividing two]\label{lem:parityproduct}
Let $H$ be a finite monoid with $x^a=x^{a+2}$ for some $a\ge1$
and all $x\in H$. Fix a map from a finite alphabet to $H$. A fixed
formula with order, letter tests and ordinary and parity quantifiers
on positions can test for any specified word product. A fixed nesting of
such tests stays in $\mathcal F$ if each position has a unique polynomial-length
address and domain, order and letter tests are uniformly in $\mathcal F$
given the outer addresses.
\end{lemma}
\begin{theorem}[Normal form]\label{thm:normalparity}
One has $\mathcal F=\mathsf{BPP}^{\parP}$. For Boolean circuits $C$
with three explicitly listed input blocks, deciding
\[
                 \forall x\,\exists y\,\bigoplus_z C(x,y,z)
\]
is complete for this class under deterministic polynomial-time
many-one reductions.
\end{theorem}

Vinay~\cite[Theorem~1.1]{vinay} identified the parity hierarchy with
$\mathsf{BP}\cdot\parP$. For its three-block collapse see
Rothe~\cite[p.~165, Definition~3.4 and footnote~2]{rothe}
and the closure results of~\cite{toda,rr}. We give the quantifier
order and deterministic reduction explicitly.

The product lemma specializes the modular quantifier method of
Straubing, Th\'erien and Thomas~\cite[Prop.~1(b) and Thm.~2(b), p.~291]{stt}.
For a fixed target, the syntactic monoid of the product language
inherits $x^a=x^{a+2}$ as a quotient of the word morphism's image.
Cancellation gives $x^2=e$ in each subgroup with identity $e$.
All subgroups are thus elementary abelian $2$-groups, so the prime set
$\{2\}$ suffices in their criterion with ordinary quantifiers.
Our proof in \cref{sec:logicproofs} uses local divisors directly.
The normal form yields this upper bound and the source problem
in \cref{sec:exactlower}.

\subsection{Random access}\label{sec:compressed}
A ratio of binary integers can have exponential period. For separate
displays the least common multiple of the listed periods can be
superpolynomial in their total length. We access digits by binary index.

For $m=3$, convert separate displays to ratios and multiply the
coordinate denominators to obtain $D$.
Each separate display with prefix length $a$ and period length $b$
has denominator dividing $2^a(2^b-1)$, so $D$ has polynomial bit
length in either encoding. Except for a deterministic side, start
with zero slack at depth zero and take
\begin{equation}\label{eq:J}
                          J=D\binom{n+1}{2}+1
\end{equation}
steps. By \cref{prop:graph} such a path suffices. At interval
boundaries we may impose any conditions necessary for infinite continuation.
The horizon $J$ and each cut index $j$ have polynomial bit length.
Computing $f_j(a/d)=((2^ja)\bmod d)/d$ by modular powering takes
$O(\log(j+2))$ multiplications modulo $d$. The next digit is
$\lfloor2f_j\rfloor$. Sums over denominator $D$ use
$O(\log D+\log(n+2))$ bits. Thus digit counts, slack sums and real
endpoints are locally computable in polynomial time.

\subsection{The six correction bits}\label{sec:bits}
When rows bind, put $L=\ceil l$, $H=\floor h$ coordinatewise
in \eqref{eq:real}. Starting with the integer points of the real
slice at $J$ and working backward, each nonempty tight slice has bounds
\[
                       L_i+x_i,\qquad H_i-y_i,\qquad x_i,y_i\in\{0,1\},
\]
because the inward discrepancy stays strictly below two.
Use primes for the successor. Before tightening, the predecessor
corrections are
\[
 \bar x_i=x'_i\one_{\{L'_i+\ell_i-b_i\ {\rm even}\}},\qquad
 \bar y_i=y'_i\one_{\{H'_i+r_i-b_i\ {\rm even}\}}.
\]
Indeed $2l_i=l'_i+\ell_i-b_i$ and similarly for $h_i$.
After halving an integer numerator, a unit increment survives the
ceiling, or a unit decrement the floor, exactly for even numerators.
For distinct $i,j,k$, \eqref{eq:tight} gives
\begin{align*}
 x_i&=\max\big(\bar x_i,\ s-L_i-H_j-H_k+\bar y_j+\bar y_k\big),\\
 y_i&=\max\big(\bar y_i,\ H_i-s+L_j+L_k+\bar x_j+\bar x_k\big).
\end{align*}
Reject any mask decoding to an empty or nontight slice, any empty
raw predecessor, and any tightened endpoint outside its two allowed
values. For surviving inputs let $w$ be the mask after parity suppression in
the cycle order of \cref{fig:ring}, and $w^*$ its simultaneous
tightening. In each threshold $c+w_v+w_u>0$, $c$ depends only on
the layer. For $c\ge1$, $c=0$, $c=-1$ and $c\le-2$ use respectively
a set-to-one gate, an OR gate, an AND gate and no gate.
Parity suppression only resets bits to zero. Each subsequent gate
only adds ones and fixes $w^*$ by tightness. Thus $w^*$ bounds a
sweep from above. Conversely, each update sees neighbors
at least as large as in $w$, so one sweep attains $w^*$.

Each letter acts on 64 masks and one absorbing failure state.
Since rejection depends only on the layer and input mask, it
precedes all gates. All survivors use the same sequence for that
layer. By \cref{lem:ring} every word, even across instances, has
only cycles of lengths one and two. Each transformation $f$ in
this fixed monoid satisfies $f^{65}=f^{67}$, so
\cref{lem:parityproduct} applies to the backward word.
\subsection{Composing intervals across negative cuts}\label{sec:marks}
With three columns, $-2\le s_j\le n-1$. At a negative cut, test whether group masses
$u_g+\sum_{i:N_i=g}f_j(p_i)$ can supply the column fractions.
Equivalently, add the row slacks to the group masses in
\eqref{eq:real} and test membership of zero in the resulting
real slice. Its lower endpoints exceed $-1$ and each upper
endpoint is at most the sum of the other two column fractions,
strictly below two.

Mark the cuts with $s_j=-1$. A column absorbs less than one unit,
so each slot at a negative cut needs at least two neighbors. Its type
is one of the three pairs or the full type $F$, provided such a row exists.
\paragraph{The two-slot suffix.}
At $s_j=-2$ integrality forces $U_j=0$ and $V_j=2$.
All column fractions are positive since any two sum to less than two.
Thus the two slots must cover all three columns, leaving seven type
multisets. Both slots may occupy one full row.

All later row digits vanish. Hence $s=-V$ stays in
$\{-2,-1,0\}$, with zero absorbing. Since
$V_{j+1}=4-\one^\top b_{j+1}\in\{1,2\}$ when $V_j=2$,
a run at $-2$ can end only at a mark. Between consecutive marks
the interior consists of nonnegative cuts followed by a possibly
empty run at $-2$.

An internal step activates two columns. Keep both slots by matching
one child of each to distinct active columns. Each slot meets the
active pair and together they cover it. On exit to $-1$ all three
columns are active. To retain either slot, match both children
of the other to distinct neighbors, leaving the third column to
the retained slot. Coverage and degree guarantee this choice.

The possible exit types are precisely the entering types that pass
the exit real test. No new type appears. Scaling the exit allocation and intervening
matches back gives a real allocation at each earlier cut, so testing
marks and run entrances suffices. If the horizon ends inside a run,
keep both slots to its end. Only a finite path is required there.

\subsection{Putting the two products together}\label{sec:exactupper}

The six-bit maps of \cref{sec:bits} satisfy the power identity of
\cref{lem:parityproduct}. For the outer product, we find a loop or
two-cycle in each cyclic strongly connected component of every
product of interval relations.

\begin{proposition}\label{prop:parityupper}
With three columns, both \Feas{} and \Size{} belong to
$\mathsf{BPP}^{\parP}$ for separate displays and for ratios of binary integers.
\end{proposition}
\begin{proof}
Fix the graph and reject isolated labels. A single row must allow
all columns and then realizes the optimum. Otherwise all masses
are below one and initial slack is zero. The phase argument of
\cref{prop:graph} needs only $-2\le s_j\le n-1$. Use $D$ and $J$
from \eqref{eq:J} with the random-access bounds of \cref{sec:compressed}. For $a/d$, evaluating
$f_j=((2^j\bmod d)a\bmod d)/d$ takes time polynomial in the input
and address lengths even for an exponential period.

\paragraph{The inner product.}
At a mark $s_j=-1$ label pairs by the missing column
$i\in I=\{1,2,3\}$. Between successive marks, $xRy$ means a
grouped path joins those types as in \cref{sec:marks}. Require
each endpoint type to occur in the graph and pass the real test,
even if its row still has zero floor. Impose only transitions and
boundary tests here. The entry vector and outer product enforce
reachability from depth zero. Treat initial and terminal intervals
similarly. Specify a two-slot suffix by its first index and an
admissible multiset. Its exit test needs only ordinary quantifiers
by \cref{sec:marks}. Scan backward from this entrance or, without
a suffix, from the right boundary.

To handle switches, let $f_j(g)$ sum the individual row fractions
in group $g$. With $c_g$ from \eqref{eq:group},
\[
  2\big(f_j(g)+u_g\big)=f_{j+1}(g)+u'_g+c_g .
\]
Thus the real endpoint recurrences include row slacks at either
end, and the integer inverse uses $c_g$ copies. Reject negative counts.
Write $z_j=(s_j)_+$ for total column slack, zero at negative cuts.
Use $s=z_j$ and $t=z_{j+1}$ in \cref{lem:box} and the mask updates,
including both interval ends. For $A=\sum_g c_g$, the digit
recurrences and $\sum_g u_g=(-s_j)_+$ give the required total
$A+z_{j+1}=2z_j+\one^\top b$.

At a terminal nonnegative cut round the real bounds inward, test
emptiness and tighten once before encoding. At a negative right
boundary start with the tested singleton of bounds $0,0$.
Require zero in the final slice at the left boundary (depth zero
or a mark). By \cref{sec:marks} the initial discrepancy is strictly
below two. Each inverse halves it and adds at most one, preserving
the six-bit representation.

As in \cref{sec:bits}, invalid or nontight masks fail and survivors
share one gate word per layer. On a reverse scan between cuts $p<q$,
the letter at offset $h$, $0\le h<q-p$, uses the transition from
$q-1-h$ to $q-h$ and is locally computable on all 64 masks and
the absorbing failure state. Every product $f$ satisfies
$f^{65}=f^{67}$ by \cref{lem:ring}. Thus \cref{lem:parityproduct}
tests each entry at fixed depth, including the entry and exit vectors
for the first and last marks. If the last mark is $J$, its exit test
is simply the boundary test. Without marks one interval suffices.

\paragraph{An interval with alternating signs.}
Take $p=(1,1,4)/6$, $q=(2,2,2)/6$ and neighborhoods $A,A,BC$.
At depth one the third row holds one slot. Positive depths alternate
between $(U_j,V_j)=(1,2)$ at odd cuts and $(2,1)$ at even cuts.
Entering an even cut, the third row's children take $B,C$, leaving
column slot $A$. Next the first two rows consume its children and
the third row is reserved. Thus consecutive marks give a loop at
the pair missing $A$. Scanning backward from the right mark gives
column slack totals one and zero.

\paragraph{Two restrictions on an interval.}
For a relation $R$ write $xR=\{y:(x,y)\in R\}$. If the graph has no
row of type $F$, add an isolated loop at $F$ to each interval
relation and exclude $F$ from both entry and exit. The answer is
unchanged. In every case the resulting relation satisfies
\begin{enumerate}
\item If $R\cap(I\times I)$ is the graph of a permutation of $I$,
      that permutation is the identity.
\item Either $F\in FR$ or $\bigcup_{i\in I}iR\subseteq FR$.
\end{enumerate}
When a full row exists, a boundary admitting a pair also admits
$F$. Move the allocation of just the extra unit to that full row,
keeping the fractional parts of all rows unchanged.

Suppose all cuts in the interval are negative. Given a path,
we can retain its starting type to the end whenever that type
passes the final real test. Indeed on the first step, if the
type disappears, both children were matched to distinct columns.
A newly reserved row can instead supply one of these columns,
since it has at least two neighbors. Reserve the freed child.
For two slots this still covers all columns, since the
other reserved type differs from the original pair or one
of the types is full. Now use \cref{sec:marks}. Thus a
permutation on pairs must fix them, since every pair then
passes the final test. If present, $F$ passes both endpoint tests whenever
a path exists. It can imitate the initial type and retain a child,
giving a loop at $F$.

Otherwise the first step matches both children, so $F$ when
present can imitate the starting pair, proving restriction 2.
Assume the restriction to pairs is a permutation and choose
three witness paths. At any tie the paths could exchange suffixes at
the common zero state, creating an extra pair edge. Thus the initial nonnegative cuts are positive.
The step from $-1$ to a positive difference must reach one,
with no active row and all three columns active. The two
children of the pair missing $i$ must match its two distinct
neighbors, leaving the unit vector $e_i$.

A two-slot suffix would force $U_j=0$ from its entrance onward
by \cref{sec:marks}. At the right mark the column fractions sum
to one, so at least two are positive. The lone reserved row must supply
them all. At most one pair can therefore pass the exit test,
contradicting surjectivity onto $I$.

Thus every intermediate cut is positive.
For each target pair $t$, compute its backward slice separately at
each intermediate cut. The visit of its chosen path is private in
that slice, since a suffix reaching any other target would again
give an extra pair edge. On leaving the positive run each target $t$ reserves
one active row missing $t$. Let $\ell_i,r_i$ count forced and
allowed copies before reservation. The forced counts do not
change, and the allowed count at $i$ drops by $1-\one_{\{i=t\}}$.
Thus the first raw inverse has endpoints
\[
 L_i(t)=\ceil{(\ell_i-b_i)/2},\qquad
 H_i(t)=\floor{(r_i-1+\one_{\{i=t\}}-b_i)/2}.
\]
These have the form of \cref{lem:private}. Tightening and each
subsequent inverse through the positive cuts preserve this form
because private points persist. At the first positive cut the
private point for $t$ must therefore be $e_t$. Comparing with the
forward step gives $i=t$. This also covers a single intermediate
cut.

\paragraph{Products of the restricted alphabet.}
Restriction 2 survives multiplication. If $P$ has no loop at
$F$, its inclusion persists under right multiplication by $Q$.
Otherwise either both factors have the loop or the entire
image of $Q$ lies in $FQ\subseteq F(PQ)$.

We claim that every cyclic strongly connected component of
a product $R$ contains a loop or a two-cycle. Otherwise it
omits $F$, which has a loop or no incoming edge, so it must
be a directed three-cycle on $I$. Choose three witness paths
through the word. They never meet at the same cut, since
exchanging suffixes would give an extra edge on $I$.

If the path from $i$ to $j$ visits $F$ at some cut $R=PQ$,
then $iPF$ forces $FPF$ by restriction 2. Also $FQF$ holds,
or $iR$ would include the entire image of $Q$, including $I$.
Thus $iRF$ and $FRj$, placing $F$ in the same component.
So the paths occupy $I$ at every cut. Each letter restricts
to a permutation there, since any extra edge gives another
edge of $R$ on $I$. This contradicts restriction 1.

Hence $R^{14}=R^{16}$. Indeed any walk of length at least
four visits a cyclic component. Insert a round trip twice to
visit a vertex on a loop or two-cycle without changing parity.
Shorten each part before and after that vertex to length at
most seven by deleting repetitions of a vertex and parity.
We can now add any even length at that vertex.

\paragraph{The outer scan.}
At each mark with a successor mark use their interval relation.
Elsewhere in $0,\ldots,J$ use the identity. Test successive marks
by checking both endpoints and universally excluding intervening
marks. Specify first and last marks similarly. Test a candidate
relation $R$ by conjoining its sixteen entry tests or their
negations, using the convention for an absent full type. Quantify
the next mark once outside the conjunction. Include the identity
case for positions without an outgoing interval.

These predicates partition the addresses and use only lower-level tests.
Given the two endpoints,
the inner scan never calls the outer product. Thus
\cref{lem:parityproduct} tests at fixed depth whether the forward
product connects some entry type to some exit type, even for a
single mark. Use one fixed-width binary code per index, guard
quantifiers by their domains and substitute each letter test as
a Boolean predicate. Parity then counts positions independently
of the number of witnesses for a letter.

\paragraph{Correctness and budget.}
Every infinite schedule passes the boundary tests. Conversely,
\eqref{eq:group} lifts each grouped step from every labeled
realization of its source. Accepted intervals therefore concatenate
to a labeled path through cut $J$, repeating a phase and slack state.
Keep the prefix up to the first visit and repeat the intervening
segment forever, discarding the remaining suffix. This gives an
infinite schedule on the same graph.

For \Size{} an extra existential quantifier chooses the $3n$
incidence bits of a graph with at most $K$ allowed pairs. Quantifier
depth stays fixed, so \cref{thm:normalparity} gives the bound.
\end{proof}

\section{The matching lower bound for three columns}\label{sec:exactlower}
A constant number of residue tests per row implements the two-state
computation of \cref{sec:pairtest}. The constructed graph always admits an ordinary coupling.
Attaining the minimum bit cost encodes the answer.
\begin{proposition}\label{prop:paritylower}
With three columns, \Feas{} and \Size{} are
$\mathsf{BPP}^{\parP}$-hard under deterministic polynomial-time many-one
reductions for separate displays and for ratios of binary integers.
After a polynomial prefix both constructions have two active rows,
one column digit and one column slot at each step. Each row has one
set bit per tail period of its own. For \Feas{} we may require
$C_*=3$ and the existence, on both yes and no instances, of an
ordinary coupling positive on every allowed edge.
\end{proposition}

\begin{proof}
By \cref{thm:normalparity} it suffices to decide
\[
             \forall x\ \exists y\ \bigoplus_z \phi(x,y,z)
\]
for a Boolean circuit $\phi$ specifying the input block lengths.
An empty block has one assignment, the empty string. Use gates of
fan-in at most two and designate an output gate, appending a copy
gate if necessary. Determinism gives each input a unique consistent
gate vector, even on rejection. We implement the product of
\cref{prop:twostate} on separate digit periods, reading only a
constant number of residues per bit test.

\paragraph{An ordered enumeration by local tests.}
A frame spans a fixed number of consecutive digit positions. In each
round the frame index $t$ runs from $0$ to $M-1$, with $M$ chosen
below. Selected frames will enumerate, in order, the strings
\[
                         (x,y,\tau_1,\tau_0,z,v),
\]
where $\tau=2\tau_1+\tau_0$ is a tag and $v$ lists the gate values on
$(x,y,z)$. Number the $b$ bits of this tuple from $1$ to $b$, most
significant first.

Assign consecutive odd primes to $b$ disjoint sets, one per bit.
Close set $i$ when its product $P_i$ first exceeds $(b+1)2^b$.
Each prime at least doubles the product, so $O(b)$ primes suffice
per set. The first $O(b^2)$ odd primes have polynomial size by
\cref{sec:clockproof}. Put
\[
       M=\prod\nolimits_{i=1}^bP_i,\qquad
       d_i=(M/P_i)\ceil{P_i/2^i}.
\]
Write $d_i/M=2^{-i}+\eta_i$. Then
$0\le\eta_i<1/P_i$ and $\sum_i\eta_i< b\,2^{-b}/(b+1)$.
The smallest gap between successive binary fractions is $2^{-b}$. Hence $\sum_i d_i<M$ and
$d_i>\sum_{j>i}d_j$ for each $i$. All these integers have polynomial
bit length.

Choose one prime $p_i$ in set $i$ with $d_i\not\equiv0\pmod {p_i}$.
Such a prime exists since $M/P_i$ is coprime to $P_i$ and the rounded
factor is strictly between zero and $P_i$. If $t\bmod p_i$ is zero or
$d_i\bmod p_i$, set $\alpha_i$ to zero or one, respectively.
Any other residue fails the test and gives a fixed default bit.
For every other prime $p$ in this set require
$t\equiv\alpha_i d_i\pmod p$, even when $p$ divides $d_i$. All other
$d_j$ vanish modulo $p$. The Chinese remainder theorem therefore
assigns exactly one passing frame to each bit string, namely
$t=\sum_i\alpha_i d_i$. The strict inequalities for the weights put
these frames in lexicographic order.

Add one consistency test per gate, reading at most three representative
residues. Each $(x,y,\tau,z)$ admits exactly one consistent $v$, regardless of
acceptance. A frame is valid if its address and gates pass all tests,
each involving a constant number of primes.

\paragraph{Layers and controlled operations.}
Use columns $A,B,C$, write $U=\{A,B,C\}$, and abbreviate
neighborhoods by listing their members. A layer $(c;G,H)$ supplies
a column digit at $c$ and two rows with neighborhoods $G,H$.
On input slot $s$, the two rows take one unit each from the multiset
$\{s,s,c\}$, leaving the output slot, by \eqref{eq:transition}.
We justify the slot counts below. Compose relations in reading order.
From $A$ or $B$, every surviving path will end the operation in
$\{A,B\}$. Write $I$ for identity on these states.

Each operation has a list of flags, one per test, set on failure.
Only row neighborhoods depend on the flags. All layers occur.
To transfer a slot from $u$ to $w$ with $u\ne w$, scan the list
twice in the same order, using one layer per flag on each pass.
\[
\begin{array}{c|cc}
 &0&1\\ \hline
 \text{first pass}&(w;U,w)&(w;U,uw)\\
 \text{second pass}&(w;w,U)&(w;w,U\setminus\{u\})
\end{array}
\]
On the first pass every slot can stay and a set flag permits
$u\to w$. On the second pass the first row takes $w$, and a set
flag kills any path still at $u$. Thus $u$ moves to $w$ exactly
when some flag is set. All other inputs persist. The list $(1)$
gives an unconditional transfer.

Each operation realizes the stated relation for an all-zero list
and $I$ otherwise.
\begin{enumerate}[label=(\roman*)]
\item $X$ exchanges $A,B$. Use the transfers $A\to C,B\to A,C\to B$
with the given list, then the same three transfers unconditionally.
The first triple swaps the data states exactly when a flag is set.
The second always swaps them.
\item $J=I\cup\{(B,A)\}$. Start with $(C;U,BC)$, which offers the
extra move $B\to C$. For each flag use $(C;C,AB)$ on one and
$(C;C,U)$ on zero. These preserve $A,B$ and a one kills $C$.
Finish with an unconditional transfer $C\to A$.
\item $E=\{(B,A)\}$. First apply the controlled exchange in (i).
For each flag use $(C;U,BC)$ on one and $(C;U,C)$ on zero.
Thus $B$ can also reach $C$ exactly when some flag is one. Finish
with $(B;AC,BC)$ followed by $(C;AB,C)$. The former fixes $A$, kills $B$ and
sends $C$ to $B$ or $C$. The latter fixes $A,B$ and kills $C$.
A set flag disables the exchange and lets $B$ survive via $C$,
giving identity. Otherwise the exchange occurs and only the
original $B$ survives, at $A$.
\end{enumerate}
Thus no operation passes $C$ to the next.

\paragraph{Reading the quantifiers.}
Start each frame with two unconditional triples from (i). These
twelve layers fix both inputs and provide ordinary transportation
slack. Then perform $X,J,E$ in order, each with all validity tests
and the requirements below, one flag per bit comparison.
\[
\begin{array}{c|l}
 X & \tau_0=0,\quad \text{output gate equal to one}\\
 J & \tau=1,\quad z=0^{|z|}\\
 E & \tau=3,\quad y=1^{|y|},\quad z=0^{|z|}
\end{array}
\]
Invalid frames act as the identity on the data states. Each input and tag has a unique
consistent gate vector, so the round yields the ordered product of
\cref{prop:twostate} with identities inserted. Each closing letter
can output only $A$, so a successful round repeats. If a universal
block fails, no path from $A$ passes the first round.

For empty $x,y$ and one-bit $\phi(z)=z$, deleting identities leaves
$XJXE$, which can return $A$ to $A$. Putting $z$ before the tag
would start with $JE$ at $z=0$ and reject.

\paragraph{Digit strings and the initial slot.}
The frame length $F$ is polynomial in the circuit size. At depth one only
column $A$ has a set bit. Frame zero starts at depth two.
At each offset each of the two row roles reads at most one flag,
hence at most three primes. Let $q$ be their product without
repetition, or one for a constant role.
For each residue $a\bmod q$ give the role a fresh row with the
neighborhood prescribed at $a$. In each block of $q$ frames its
only set bit is at this offset in frame $a$. Thus exactly the
prescribed rows are active. Each $q$ divides $M$. With $p_{\max}$ the largest prime, $Q=\max q\le p_{\max}^3$.
There are at most $2FQ$ rows, each with period at most $FQ$.
Their blocks use at most $2F^2Q^2$ bits in total. Column digits
repeat every $F$ positions. The initial twelve layers ensure that
every column has both a zero and a one in each frame.

All marginals are positive and strictly below one, and the expansions
are canonical. The tail counts $(2,1)$ at every depth after depth one
give total masses $2\sum_{j\ge2}2^{-j}=1$ on the rows and
$1/2+\sum_{j\ge2}2^{-j}=1$ on the columns. For every cut $j\ge1$,
summing the digits strictly after the cut in units of $2^{-j}$ gives
$(U_j,V_j)=(2,1)$. Thus rows bind strictly, every row digit is used
immediately, and exactly one column slot persists. No leaf stops at
depth one, so the initial slot is $A$. By \cref{lem:stop} the existence
of an infinite legal run decides \Feas{} and
\[
                       C_*=1+\sum_{j\ge1}2^{1-j}=3 .
\]
We construct separate displays without listing the $M$ frames.
A length-$h$ prefix and length-$d$ repeating block give denominator
$2^h(2^d-1)$, hence polynomial-time conversion to binary ratios.

\paragraph{An ordinary coupling for either answer.}
Measure mass in units of $2^{-1}$ at tail entry. In the first twelve
layers of frame zero, match the initial slot and arriving digits.
The six transfers end at
$C,C,B,B,A,A$. At layers $1,5,9$ respectively the transfer starts
at its source, so both rows can take that source. A full-neighborhood
row is therefore matched to $A,C,B$ respectively. For any nonempty proper
column set $D$, at least $2^{-9}$ of the capacity of $D$ has gone to a
row with a neighbor outside $D$. The remaining row mass is
$2\cdot2^{-12}$. Consequently the capacity of $D$ exceeds
the entire mass of rows confined to $D$ by at least
$2^{-9}-2\cdot 2^{-12}=3/2048$ in these units, or $3/4096$ in
probability. With $e$ edges, preassign
$\delta=\min\{\min_i p_i,\min_k q_k,3/4096\}/(2e)$ to each edge.
Every margin and every proper cut loses at most $e\delta$, so the
remaining transportation inequalities hold and a flow completes the coupling.

\paragraph{Support.}
Apply \cref{lem:force} to the graph with $e$ allowed edges. Its $e$
prepended positions force every edge and leave one live prefix for
the original instance. The threshold is $e$, the tail period lengths
are unchanged, and the new unrestricted mean is
$\sum_{j=0}^{e-1}2^{-j}+3\cdot2^{-e}=2+2^{-e}$. This proves both
hardness statements.
\end{proof}

\Cref{tab:checks} compares quantified truth and layer assignments on
small three-column instances.

\section{PSPACE-completeness for four columns}\label{sec:four}
We run one permutation program in two ways, first with the two-slot
moves of \cref{sec:cells}, then with column digits encoding the
instructions to keep the excess at six.

\subsection{A long word from short local periods}\label{sec:clock}
\begin{lemma}[Permutation clock]\label[lemma]{lem:clock}
From a closed quantified Boolean formula one can construct, in polynomial
time, a polynomial-length frame of conditional permutations on five
positions. Each instruction depends on at most one bit of one residue
$t\bmod p_i$ for polynomially bounded primes $p_i$. Over the
$M=\prod_i p_i$ frames indexed from $0$ through $M-1$, the product is
the identity for a true formula and $P^{-1}$ for a false formula, where
$P$ is a chosen five-cycle. The last frame is recognizable by the
simultaneous tests $t\bmod p_i=p_i-1$.
\end{lemma}

We apply Barrington's simulation twice, first to turn the formula
into an implicit exponential word, then to compute each letter from
residues using polynomially many conditional instructions.
\Cref{sec:clockproof} gives the address circuit and multiplication order.

\subsection{An infinite clock with no additional slots}\label{sec:guards}
Use the two-slot moves of \cref{sec:cells} for the four-column
lower bound in \cref{thm:boundary}. Start at $01$ and take
$P(03)=01$ in \cref{lem:clock}. Close each frame with a disabled $R$ walk
followed by a test preserving all five data positions until the last frame. At
the last test the program sends $01$ to $01$ on truth and to $03$
on falsehood.

\begin{table}[ht]
\centering
\caption{Closing a frame with six row neighborhoods.
Changes refer to cells. Omitted data loops persist.}
\label{tab:guard}
\begin{tabular}{@{}lcll@{}}
\toprule
Step & Digit & Active rows & Change on cells\\
\midrule
$D$ & $2$ & $01,12,23$ & $23$ dies, $13$ can also reach $23$\\
Mark & $2$ & $01,02,23$ & $23$ dies, $03$ can also reach $23$\\
Skip & $2$ & $02,12,23$ & Identity\\
Restore & $0$ & $12,02,03$ & $03$ dies, $23$ can also reach $03$\\
\bottomrule
\end{tabular}
\end{table}
Append $D$, one mark or skip per prime, restore and $D$.
Mark if $t\bmod p_i\ne p_i-1$, otherwise skip.
The steps in \cref{tab:guard} relabel \cref{tab:move} and its disabled version.
If any marks occur, only the last can supply $23$ at restore.
The path from $03$ via $23$ then restores $03$, preserving all five
data positions. Without marks, the first $D$ can give $13$ an extra
route to $03$. Of the two possible data inputs at this test, $01$ persists and $03$ dies.
Any residual $23$ must stay until the next enabled move or initial
$D$ kills it, or become a double. Doubles never become cells.
A double at $x$ dies at a disabled step with digit $z\ne x$ because
two rows require the sole $z$. Thus no double survives the disabled
$R$ walk with digits $3,2,0,2,1,0$, proving the infinite-path test.

Use one row per column pair. Leave depth one empty. At depth two
activate columns $0,1,2$ and row $23$, forcing a match to $2$ and
leaving $01$. Each tail position activates three distinct rows and
one column. Both laws sum to one, with prefix and tail contributions
of $1+3$ and $3+1$ quarters, respectively. The disabled walk supplies
recurring zeros in each coordinate. The survival probability is $3/2^j$ at depth
$j\ge2$, so the mean is $7/2$. At each of the $F$ tail offsets
tabulate the three active rows by residue of the controlling prime
(modulus one for constants). With largest prime $p_{\max}$ this gives
at most $3Fp_{\max}$ streams of period at most $Fp_{\max}$, disjoint
within each row. The denominator product has $O(F^2p_{\max}^2)$ bits,
proving the six-row lower bound for ratios.

For separate displays split each row into these streams,
assigning its prefix digit to one constituent. The active
constituent is unique and rows bind, so the possible column
assignments are unchanged. Each row then has one set bit per tail period.
Apply \cref{lem:force} for the budget and \cref{prop:graph} for membership.
This proves the four-column part of \cref{thm:boundary}.

\subsection{Six extra pairs in both encodings}\label{sec:sixfields}
Splitting rows in \cref{sec:guards} can require many extra pairs.
To keep the six flexible rows intact, encode all control bits in
local column digits and realize them inside uniform columns using
degree-one rows. A local schedule matches every available unit of
the six rows at each layer, leaving no row slack. The local margins have equal total mass,
possibly different from one.

\begin{proof}[Proof of \cref{thm:sixfields}]
\textbf{Three slots.}
Use \cref{lem:clock} on six rows with neighborhoods
$01,02,12,03,13,23$ in order from zero.
In one block, to be scaled below, write $X/Y$ for the sets of rows
and columns with digit one. The setup $\varnothing/0,\varnothing/2$
leaves three column slots $002$. Each later letter $X/Y$ has
$|X|-|Y|=3$, preserving the slot count. Discard monochromatic triples.
At any cut, each of a column's three neighboring rows has future
fractional mass strictly below one cut unit, so together they cannot
supply three slots there. Among the sixteen remaining triples, take
$002,011,022,112,122$ as data positions with reachability bits
$a,b,c,d,e$. Put $z=012$ and $L=0124/3,\ 123/\varnothing$.
\[
\begin{array}{c|l|c}
 &\text{word}&\text{data output}\\\hline
 I& L,\ 1345/1,\ 0125/3,\ 0134/3,\ 0235/3,\ 0145/2&abcde\\
 T& L,\ 1345/1,\ 0125/3,\ 0134/2,\ 0235/0,\ 0145/3&adcbe\\
 C& L,\ 0124/1,\ 1235/1,\ 0134/2,\ 0235/1,\ 1235/0,&bdeca\\
  &\quad 0145/2,\ 0345/0,\ 0134/0,\ 2345/0,\ 1234/0&
\end{array}
\]
The output strings give the reachability bits when $z$ is absent
at entry. Initially $z$ is absent. At complete word boundaries only $z$ reaches
$z$. All other off-data inputs die within each word. Also $I$ cannot output $001$
without $z$. To verify the table, label each of the sixteen positions
distinctly. At each letter double each triple, add $Y$ and remove one
neighbor per row in $X$ in all ways. Discard monochromatic triples
and union the labels at each output. Each data output receives the
indicated input and $z$. With $P_s$ the labels at triple $s$ and
$e_i$ one copy of $i$, the recurrence is
\[
 P'_t=\bigcup_{\substack{s,\,h\\
 t=2s+\sum_{i\in Y}e_i-\sum_{r\in X}e_{h(r)}}} P_s ,
\]
where $s,t$ range over the sixteen triples as multiplicity vectors and
$h(r)$ ranges over the two neighbors of row $r$. This requires at most
$16\cdot 2^4$ choices per letter. The supplementary programs
\texttt{six-fields.py} and \texttt{six-hall.py} check the calculation
by enumerating assignments and by testing Hall inequalities, respectively.

In input-to-output order $C=(0\,4\,2\,3\,1)$ and $T=(1\,3)$.
The five conjugates $C^jTC^{5-j}$ swap endpoints of edges in
a connected graph and thus generate $S_5$. Replacing the central
$T$ by $I$ disables an exchange without changing row digits.
One bit can thus toggle a permutation or select between two by
enabling their words on opposite bit values.
Use $P=C^{-1}$ in \cref{lem:clock}, so falsehood sends $002$ to $122$.

\paragraph{Recognizing the last frame.}
At the end of every frame run $I$, a field and $I$ again.
For $w$ last-frame tests let $f_i=\one_{t\bmod p_i\ne p_i-1}$ indicate failure of test $i$ and $F=\sum_{i=1}^w f_i2^{w-i}$.
Read $T_0=2^w-F$ in $w+1$ bits, most significant first.
The leading bit is one exactly when every test passes. Use rows
$0123$ there and $0125$ at lower bits. Columns $3,2$ denote zero
and one, respectively. For either low letter or a zero head,
each data position has only itself and $z$ as predecessors,
and $z$ only itself. At a one head the predecessor sets for the
five data positions and $z$, respectively, are
\[
 \{001,002\},\ \{001,011\},\ \{002,z\},\ \{011,z\},\ \{z\},\ \{001,z\}.
\]
The preceding $I$ removes $001$ even after $C$. The field is identity on
data until the last frame, when it gives $(a,b,a,b,0)$.
At entry to the first round's last field, only $122$ on falsehood
or $002$ on truth is reachable among the data, with $z$ absent.
On falsehood no data survive and the final $I$ kills all stray paths.
On truth return to $002$ and repeat.

Every frame contains $I$, which gives each row recurring zeros and
ones and each column recurring zeros. Thus all expansions are canonical.
Starting with $s_0=0$, set $s_j=2s_{j-1}-|X_j|+|Y_j|$ at letter $j$.
We get $s_1=1$ and $s_j=3$ for $j\ge2$. Since
\[
 \sum_{i=1}^j2^{-i}(|Y_i|-|X_i|)=2^{-j}s_j\longrightarrow0,
\]
the local stream totals agree, and at each cut the sum of the column
floors exceeds the sum of the row floors by $s_j$.

\paragraph{Realizing the local digits.}
The local columns are auxiliary. The leading bit of $T_0$ depends
on all the residues, but the reduction never outputs it.
Scale all streams including setup by
$1/8$. Use three pendant rows of mass $1/8$, one each at
$0,1,3$. At column $i$ with unscaled stream value $Q_i$ add
pendant rows of total mass $(1+\one_{i=2}-Q_i)/8$.
At ordinary positions use one complement digit per column plus
one extra unit at $2$. Each depends on at most one small residue.
Use a distinct row for each stream and offset, repeating with its own period.
In each guard field the digits at $2$ encode $T_0$, those at $3$
its complement. Columns $0,1$ each take the full complement
of their zero field. At $3$ use two streams encoding
$0(1-f_1)\cdots(1-f_w)$ and the integer one. Their sum as integers
is $(2^w-1-F)+1=T_0$. At $2$ take their individual complements, totaling
$2(2^{w+1}-1)-T_0$. Thus each field position adds exactly
two pendant row units across these two columns, each digit depending
on at most one residue. Again give each stream its own row at each offset.
Put the two setup letters in the prefix and omit zero rows.
If the frame length is $B$, each flexible row repeats every $B$
digits. Each pendant tail is confined to one offset, so has recurring
zeros and period $B$ or $Bp_i$ for one prime $p_i$. Tabulate at most
six pendant streams per offset, each over its own residues. This uses
$O(B)$ rows and $O(B^2\max_i p_i)$ display bits without expanding
the $M$ frames.

The unscaled complement streams at column $i$ thus sum to
$1+\one_{i=2}-Q_i$. Ordinary offsets use bitwise complementation
with two all-ones copies at $2$. In guard fields the integer
identities account for carries. The extra mass-$1/8$ rows outside
the streams bring each global column mass to $1/4$.

\paragraph{Equivalence and costs.}
At each cut the six local rows together have no more floor units
than their local columns. Each pendant row can give its full floor
to its unique column. By superadditivity of the column floors,
the sum of the global row floors is the global stopping target.
Any global optimum must attain each row floor at every cut.
In particular all pendant matches are fixed. Removing them leaves
total mass $Q_i/8$ in column $i$ in the limit. Hence at depth $j+3$
the six flexible rows together have stopped at most
$\floor{2^{j+3}Q_i/8}=\floor{2^j Q_i}$ strings in that column.
These local floors give exactly the three-slot transitions. Conversely,
adding the pendant matches to a local schedule attains every global
stopping target. The placement argument of \cref{lem:stop} realizes
the combined schedule by a tree.

At depths below three there are no new leaves. At depth three there
are three, at four and five there are four each, and thereafter there
are eight per depth, since $|X|+5-|Y|=8$. Thus $C_*=9/2$. Only the
six degree-two rows contribute excess. This proves the claimed
\Feas{} hardness. Applying \cref{lem:force} to the $n+6$ allowed
pairs gives the same excess for \Size{}. The forcing prefix can
change the column law and the minimum mean. Converting the separate
displays to binary ratios preserves dimensions and excess.
\Cref{prop:graph} gives membership in both encodings.
\end{proof}

\Cref{tab:checks} distinguishes the tests of the four-column permutation
program from the forward and backward checks of the six-extra-pair
instances.

\Needspace{15.5\baselineskip}
\section{Conclusion}\label{sec:conclusion}

How freely can a bit-optimal simulator choose its response rules?
Optimality fixes how many strings must have stopped at each depth
but leaves choices about their labels. These choices can interact
over arbitrarily long distances. On a six-cycle, every window of a
prescribed length can admit a solution even when no coupling meets
all targets.

With a variable number of rows, testing a prescribed list of pairs
and choosing a list within a budget are both $\mathsf{BPP}^{\parP}$-complete for three columns and
$\PSPACE$-complete for four, under either input encoding. The difference
lies in what the choices can express. With three columns, both the
backward rounding maps and the forward relations between intervals have
eventual periods dividing two. A fourth column allows arbitrary
permutations of five states. Both four-column problems remain
$\PSPACE$-complete when the list size or budget exceeds the number of
rows by exactly six.

For a fixed number of columns, a common period written out in full
permits a polynomial-time test of a prescribed list (\cref{prop:graph}).
Which relationships among the individual periods allow such a test
even when their common period is too long to expand?

\appendix
\section{The finite and logical ingredients}\label[appendix]{sec:logicproofs}
\subsection{Proof of the six-site lemma}
\begin{proof}
Suppose a cycle of length $d\ge3$ survives. Erase the failure tests
and stack the $d$ cycle masks in order, one per row. Run the same
infinite sequence of gates on each row. At any time the rows are
pairwise incomparable in the coordinatewise order. At a word boundary
a strict comparison could be iterated around the cycle, by monotonicity
and distinctness, giving a strict comparison with oneself. A comparison
inside the word would survive to the next boundary.

Interpret each of the six columns as the set of row indices having
a one there. Adjacent columns are comparable by inclusion. Indeed once
comparable, they stay so. A reset gives a constant column, an OR
update contains both neighbors, and the AND update adds only elements
belonging to both neighbors. An incomparable adjacent pair would thus
remain incomparable forever by periodicity. Neither site could be
reset, so both columns could only grow. Periodicity would make them
fixed. One word cyclically shifts all $d$ row indices, and the only
fixed subsets of that shift are empty and full, a contradiction.

Restrict now to three successive rows. Every pair is still incomparable
and neighboring sites are comparable as subsets of these three indices.
Write $S_i=\{i\}$ and $T_i=\{1,2,3\}\setminus S_i$.
To separate row $i$ from row $j$ in that order, $i\ne j$, there
must be a site of type $S_i$ or $T_j$. We claim that each
nonconstant type occurs at most once and constant sites are never
adjacent. If all singleton types occur, choose one of each. They
must alternate around the six-cycle with the other three sites.
Between distinct singletons one can place only a constant or their
union. This proves the claim in this case and, by complementation,
when all doubletons occur. Otherwise the missing singleton and
missing doubleton have the same index by the separation condition.
For the other indices $i,j$, all four types are required.
The classes $\{S_i,T_j\}$ and $\{S_j,T_i\}$ are incomparable across
classes. Passing between them in both directions consumes two
constant sites, exhausting the ring and proving the claim.

A single update cannot change one nonconstant type to another.
Such an update would grow a singleton to a doubleton. A nonconstant
neighbor would have to be comparable to and distinct from both,
impossible since it has the size of one of them. With both neighbors
constant, the trigger is itself constant. During a run of constant
values at a site its two neighbors therefore remain nonconstant and
fixed. They are distinct. At most one other nonconstant type is
comparable to both, namely the union of two singletons or the
intersection of two doubletons, with no possibility for mixed sizes.
A site nonconstant at two times thus has the same type at both.

Let the three rows be $(A,B,C)$ initially and $(B,C,D)$ after one
word, allowing $D=A$. At any site where $B$ and $C$ differ the
restricted column is nonconstant at both boundaries, hence unchanged.
Its middle entry would give $B=C$ at that site, a contradiction.
\end{proof}

For an independent finite verification, \texttt{check\_ring.py}
forms the graph of ordered triples of pairwise incomparable masks.
It applies each gate simultaneously, keeping only triples still
in the graph. All $2{,}773{,}560$ eligible shifts from $(X,Y,Z)$
to $(Y,Z,W)$ cross strongly connected components. A cycle of
length at least three would give a shift inside one component.
The analytic proof above does not require this computation.

\subsection{Proof of the product lemma}
\begin{proof}
Use the local divisor construction~\cite{localdiv}, inducting
lexicographically on the sizes of the monoid and the alphabet.
If the images are units, every image and every product squares to
the identity. Inversion reverses products and fixes each unit, so the
images commute. The letter parities determine the product.

Otherwise choose a letter with nonunit image $c$. On $Hc\cap cH$
use $(uc)\circ(cv)=ucv$ with identity $c$. Writing the result as
$(uc)v$ or $u(cv)$ proves membership in $cH$ and $Hc$, respectively,
and independence of the representations. Both bracketings of three
factors agree by writing the middle one in both forms. This monoid
is smaller because a one-sided inverse in a finite monoid is a
two-sided inverse. If $uc=cv$, induction gives
$(uc)^{\circ j}=u^jc$ for every $j\ge1$, so the identity on powers
is inherited.

Mark occurrences of the chosen letter. Unmarked intervals use a smaller
alphabet. Consecutive marks are first-order definable. Label each mark
except the last by $cbc$, testing the product $b$ on the open interval
to the next mark. Adjacent marks give $b=1_H$, hence label $c^2$.
Since $(cbc)\circ(cb'c)=cbcb'c$, the local product spans the first mark
through the last. For a single mark the empty local product is $c$.
Apply induction on monoid size to the labeled marks, substitute the
gap tests and adjoin the two exterior products by finite disjunction.

At a fixed polynomial width encode each address $u$ as $0^*1u$.
Reject the all-zero code. The first one determines $u$ uniquely.
Use the given order on decoded addresses, including for reverse scans.
Restrict existential and parity quantifiers by conjoining membership
in the domain or subword, and universal quantifiers by implication.
Each position contributes one truth value. Counting witnesses inside
a substituted test could change parity. The added quantifier depth
depends only on the fixed monoid and alphabet.
\end{proof}

\subsection{Proof of the normal form}
\begin{proof}
We include the argument using the parity simulation, isolation
and translation methods of~\cite{fortnow,vv,lautemann}.

\paragraph{Fixed random tape.}
Fix a randomized machine's tape and run it with a polynomial clock
even on hypothetical answer sequences. Combine any fixed number
of parity oracles by tagging their witness predicates.
To simulate the adaptive queries by one parity test, guess and
replay an answer transcript, keeping only accepting transcripts.
When a query has $b$ witnesses, use $b$ choices for a yes answer
and $1+b$ for a no answer, via one distinguished extra choice.
More explicitly the verifier counts
\[
  \sum_{\tau\text{ accepting}}\ \prod_{j=1}^{t(\tau)}
       \big(b_j(\tau_{<j})+1-\tau_j\big)
\]
where $b_j$ is the witness count of the next query, given the preceding
answers. At the first incorrect answer its factor is even. The correct
transcript has odd product. Pad unused answers and witness bits
uniquely. Thus $\mathsf{BPP}^{\parP}=\mathsf{BP}\cdot\parP$,
since the resulting test takes the tape as input and the reverse
inclusion needs only one query. To sum such tests modulo two,
include the summation index in the witness.

\paragraph{Randomized evaluation.}
Suppose the inner test for an $m$-bit variable has a bounded-error
algorithm with a parity oracle. Amplify its error to at most
$2^{-m-5}$ on each assignment by independent repetition. Use one
common random tape for all assignments, padded to a polynomial bound
independent of their values. Each simulation reads this tape from its
start. A union bound gives simultaneous correctness with probability
at least $31/32$. Fixing the tape as an input parameter leaves a
uniform deterministic parity-oracle computation. The preceding
paragraph compresses it inside an outer parity test without enumerating
the assignments.

For an existential quantifier, let $S$ be the set accepted on that
tape. For each $k=1,\ldots,m+1$ independently choose a uniform
binary affine map into $k$ bits. Test the parity of the number $X$
of elements of $S$ mapped to zero by adding the zero-image check
to the preceding verifier. Images of distinct inputs
are pairwise independent because their vectors augmented by a final
one are linearly independent over $\mathbb F_2$. If $S$ is nonempty
take $k=1+\ceil{\log_2 |S|}$ in the analysis. Then
$1/4<\mu=|S|2^{-k}\le1/2$ and
\[
 \Pr[X=1]\ge \mathbb E X-\mathbb E[X(X-1)]
             \ge\mu-\mu^2\ge3/16 .
\]
Conditionally on that tape, use fresh independent maps in each of
20 rounds and accept on any odd count. An empty $S$ never passes.
The unconditional error is at most $1/32+(13/16)^{20}<1/3$.

Take complements for universal quantifiers,
and amplify before fixed Boolean combinations. Fixed nesting preserves
polynomial time.

\paragraph{Deterministic reduction.}
Conversely, amplify a randomized parity-oracle machine to error
$\epsilon$ on $r$ random bits so that for $k=r+1$ both
$k\epsilon<1$ and $2^r\epsilon^k<1$. This is possible with
polynomially many repetitions, since the tape length increases
linearly and the error decreases exponentially in their number.
Pad to a fixed length. For input $w$ let $A_w$ be its accepting tapes.
Then
\[
 w\in L\quad\Longleftrightarrow\quad
 \forall u_1,\ldots,u_k\in\{0,1\}^r\
 \exists v\in\{0,1\}^r\
 \bigwedge_{i=1}^k [v\mathbin{\mathrm{xor}}u_i\in A_w].
\]
In a yes instance the union of the excluded translated sets has
density at most $k\epsilon<1$. In a no instance the expected size
of the common intersection for independent uniform translates is
at most $2^r\epsilon^k<1$, so some intersection is empty.
The conjunction is a deterministic polynomial-time parity-oracle
computation. Compress it as above and unroll its verifier with $w$
fixed into a polynomial-size circuit $C(u_1,\ldots,u_k,v,z)$,
where $z$ encodes the transcript and witnesses. This gives
$\forall (u_1,\ldots,u_k)\,\exists v\,\bigoplus_z C$.
The reduction constructs the circuit deterministically. Only the
soundness argument uses random shifts. Conversely, evaluating an
explicit circuit is a polynomial-time predicate, giving membership.

\end{proof}

\Needspace{12\baselineskip}
\subsection{Private predecessors at a change of side}\label{sec:private}
A private point of a slice belongs to it and to neither of the
other two slices.

\begin{lemma}[Three labeled targets]\label[lemma]{lem:private}
Let three nonempty slices of sum $s$, indexed by $t=1,2,3$,
have integer bounds
\[
 L_i(t)=a_i+\alpha_i\one_{\{i=t\}},\qquad
 H_i(t)=b_i+\beta_i\one_{\{i=t\}},\qquad
 \alpha_i,\beta_i\in\{0,1\}.
\]
If each slice has a private point, tightening preserves this form.
The same is true after an inverse row-binding step if the predecessors
still have private points. At sum one with nonnegative coordinates the
only possible private point for target $i$ is the unit vector $e_i$.
\end{lemma}
\begin{proof}
For distinct $i,j,k$, the extra lower bound on coordinate $i$ is
$s-H_j(t)-H_k(t)$. If $\beta_j=\beta_k$ it already has the required
form. Otherwise take $\beta_j=1,\beta_k=0$ by relabeling. A private
point of slice $k$ fails slice $i$ only by the lower bound at $i$.
Its value there must be $a_i$. Hence $s-b_j-b_k\le a_i$ and no
tightening of the lower bound is needed.

For the upper bound the unequal case has $\alpha_j=1,\alpha_k=0$
after relabeling. A private point of slice $i$ fails slice $k$ only
by the upper bound at $i$, so $\beta_i=1$ and
$s-a_j-a_k\ge b_i+1$. Even for $t=j$ the extra upper bound allows
$b_i$. This proves preservation under tightening. The raw inverse
in \eqref{eq:box} either preserves or erases a unit increment.
At sum one with nonnegative coordinates the only points are unit
vectors. If $e_i$ belongs to any other slice, it also belongs to
slice $i$: the latter has lower endpoint at $i$ at most one by
nonemptiness, the other lower bounds weaken, and the upper bound at
$i$ can only increase. This proves the last assertion.
\end{proof}

\section{Proof of the permutation clock}\label[appendix]{sec:clockproof}
\begin{proof}
Start with the PSPACE-complete truth problem for prenex formulas
with a three-literal CNF matrix. Move quantifiers to the front and
append existential gate variables after the original prefix to obtain
this form. We multiply in reading order and apply the commutator
simulation of \cite{barrington} twice, first to define an exponentially
long word, then to compute one letter by a short program on residue bits.

\paragraph{A word for the formula.}
Use AND for the two choices of a universal quantifier and OR for
those of an existential quantifier. Below them place a balanced binary
AND of clauses with two OR levels per clause. Duplicate the last
clause or literal as needed to fill each level. This implicit tree has
height $H$ linear in the input length and one gate type per level.

At a node, request a five-cycle $P$ if its truth value equals a
desired bit $e$, and the identity otherwise. A literal takes one letter.
For $P=(a\,b\,c\,d\,e')$, take $A=(a\,e'\,c\,b\,d)$ and
$B=(a\,d\,e'\,b\,c)$. In reading order $ABA^{-1}B^{-1}=P$.
At a gate of type $g$ ($1$ for AND and $0$ for OR), let $U,V$
be the child programs targeting $A,B$ with desired bit $g$.
Use eight equal blocks
\[
\begin{array}{c|cccccccc}
 e=g    &U&V&U^{-1}&V^{-1}&I&I&I&I\\
 e\ne g &P&V&U&V^{-1}&U^{-1}&I&I&I .
\end{array}
\]
A constant block places its letter first and pads with identities.
Inversion reverses the word and inverts each letter. The first product
is $P$ exactly when both children have value $g$, and identity otherwise.
The second gives $P(UVU^{-1}V^{-1})^{-1}$, interchanging these
outcomes. At the root take $e=1$. The word has length $8^H$.

\paragraph{Decoding one letter.}
The $H$ octal digits of an index select successive blocks. A constant-size
state records the desired cycle, polarity, orientation and constant-block
status. In an inverted word reflect the next block index and update
orientation. Hardwire each level's gate type and compute all prefixes of
the constant-size transition maps in parallel by balanced composition. For a leaf, the initial child choices give
variable values and the later choices address a signed literal.
A multiplexer evaluates it. A constant block emits its letter at
the first position, or its inverse at the last position when reversed,
and identities elsewhere. This is a
polynomial-time constructible bounded-fan-in circuit of logarithmic
depth and polynomial size in the original formula length.

\paragraph{Supplying the index by residues.}
Choose the first $r=2^d-1$ primes with $d$ minimal subject to $r\ge3$
and $M=\prod_i p_i>8^H$. The estimate $\pi(x)=\Omega(x/\log x)$
ensures polynomially bounded primes, and $r=O(H+1)$ since each prime
is at least two. A sieve and multiplication suffice. For residue
$a_i=t\bmod p_i$ tabulate
\[
          D_i\big((a_iD_i^{-1})\bmod p_i\big),\qquad D_i=M/p_i ,
\]
with inverse modulo $p_i$. The sum is congruent to $t$ and lies in
$[0,rM)$. A carry-save tree followed by carry-lookahead addition and
parallel subtraction of all $r$ possible multiples of $M$ recovers
the index in $[0,M)$ in logarithmic depth. Ask for its letter when
$t<8^H$, for $P^{-1}$ at $M-1$, and for identity elsewhere.

For each possible nonidentity cycle, unfold the logarithmic-depth
bounded-fan-in circuit testing for that output into a polynomial-size
formula. Apply the same commutator construction targeting that cycle.
Negation flips the desired bit. Constant expansion per level gives
polynomial length. Of the 24 programs we concatenate, at most one has
nonidentity product. Each elementary
instruction reads at most one residue bit. The extra inverse at the
last frame gives the stated output and, on truth, resets the initial
position for the next clock.
\end{proof}

For a frame of length $F$, a role controlled by one residue uses
one private row per permitted residue, active once every $Fp_i$
positions. A constant role needs period $F$. Row binding consumes
each active label immediately, so splitting preserves the transitions.

\Needspace{28\baselineskip}
\section{Reproducibility and scope of checks}\label[appendix]{sec:repro}
\begingroup
\setlength{\intextsep}{7pt plus 1pt minus 1pt}
In the source archive, open the \texttt{anc/} directory containing
the top-level \texttt{README.json}. Run the following with CPython 3.10
or later (standard library only, assertions enabled).
\par\smallskip\noindent\hspace*{1.35em}\texttt{python verify.py -{}-verbose}
\par\smallskip\noindent
If all outputs match the archive, the driver ends with
\par\smallskip\noindent\hspace*{1.35em}\texttt{PASS 8 suites. All recorded outputs reproduced.}
\par\smallskip\noindent
The index lists each suite's scripts, input domains, reference files and commands.

Separate Codex sessions used the manuscript to develop further checks.
\Cref{tab:checks} distinguishes finite enumerations from tests of selected
reduction instances.

\begin{table}[!ht]
\caption{Selected checks by driver suite and scope.}
\label{tab:checks}
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.184\linewidth}
  >{\raggedright\arraybackslash}p{.38\linewidth}
  >{\raggedright\arraybackslash}X@{}}
\toprule
Object and suites & Recorded comparison & Scope of the evidence\\
\midrule
Six sites\newline \texttt{baseline},\newline \texttt{structures}
& Both constructions find that none of the $2{,}773{,}560$ eligible
shifts stays in one strongly connected component.
& One method builds the graph directly, the other from a quotient.\\
\addlinespace
Four types\newline \texttt{structures}
& The $33{,}172$ abstract letters generate $33{,}357$ relations.
Each satisfies $R^{14}=R^{16}$.
& Some products over the abstract alphabet of
\cref{sec:exactupper} may never arise in a sampler.\\
\addlinespace
Three columns\newline \texttt{three}
& Direct evaluation and layer simulation agree on 129 circuits.
& For 14 circuits the check also encodes and decodes every marginal as a ratio.\\
\addlinespace
Four columns\newline \texttt{four}
& Truth and infinite-path tests agree on 170 quantified formulas,
121 true and 49 false.
& Physical digit tests replace the second decoder with a finite list of address comparisons.\\
\addlinespace
Six extra pairs\newline \texttt{uniform},\newline \texttt{backward}
& Forward reachability and a backward fixed point both accept the
$1{,}318$-row graph and reject the $1{,}330$-row graph.
& Both use one generator. The budget test checks the forcing prefix and its length without enumerating supports.\\
\bottomrule
\end{tabularx}
\end{table}

In the rejecting instance, two states at a period boundary admit infinite
continuations, but the prefix forces a different state, $(3,1,3,1)$.
A cycle test alone misses this obstruction. For general inputs,
\cref{sec:exactlower,sec:four} prove both directions of the reductions
and give polynomial output bounds.
\endgroup

\Needspace{8\baselineskip}
\section*{Acknowledgments}
We thank a reader of an earlier draft for suggestions on exposition, terminology and reproducibility.

\paragraph{AI statement.} OpenAI Codex assisted with literature searches and reference checks,
mathematical constructions and proofs, counterexample searches,
selection of results, writing and running verification programs,
drafting, editing and proofreading, and preparing the \LaTeX{},
Bib\TeX{} and TikZ sources. The human authors are responsible for the arguments,
references and presentation.

\end{document}